\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{booktabs,xcolor}
\definecolor{ink}{RGB}{23,65,107}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Divergence and sharp cutoffs for the unitary Lie--Trotter product formula},pdfauthor={Xuyang Peng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\HH}{\mathcal H}
\newcommand{\DD}{\mathcal D}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\sot}{\mathrm{SOT}}

\newcommand{\ran}{\operatorname{ran}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\round}{\operatorname{round}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Aform}{A\dotplus B}
\newcommand{\ext}{\widehat{\RR}}

\title{Divergence and sharp cutoffs for the unitary\\ Lie--Trotter product formula}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The unitary Lie--Trotter product formula can fail at every nonzero time
for two positive self-adjoint operators with the same operator domain.
We construct a pair for which every matrix element between nonzero
vectors diverges. The algebraic sum is closed with deficiency indices
$(1,1)$. At each nonzero time the strong operator subsequential limits
are exactly the evolutions of all its self-adjoint extensions. The same
pair has this set of strong limits for every consistent finite splitting
with real coefficients. The mechanism is a high spectral phase returning
to the low phases in a single step. Integer changes of the step count
select the boundary condition at infinity.

We also determine when spectral truncation restores convergence.
For two or more factors the universal range is that the sum of the
phase cutoffs be strictly less than $2\pi$. This answers two questions
of Ichinose. For a common admissible multiplier $\phi$ in the closed
lower half of the unit disk, the exact condition is
$\abs{1-\phi(x)}\le Kx\abs{1+\phi(x)}$ for some finite $K$ and all $x>0$.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Let $A,B$ be nonnegative self-adjoint operators in a complex Hilbert space
$\HH$. Suppose first that $Q=\DD(A^{1/2})\cap\DD(B^{1/2})$ is dense.
The closed form
\[
 q(x)=\norm{A^{1/2}x}^2+\norm{B^{1/2}x}^2,\qquad x\in Q,
\]
defines a nonnegative self-adjoint operator $C=\Aform$. Kato's form-sum
theorem \cite{Kato} (see also \cite[Theorem 5.1.5]{ZNI}) gives, for $t\ge0$,
\[
 (e^{-tA/n}e^{-tB/n})^n\xrightarrow{\sot} e^{-tC}
\]
locally uniformly in time. Does the same hold on the imaginary axis?
In the notation
\begin{equation}\label{eq:ordinary}
 P_n(t)=(e^{-\ii tA/n}e^{-\ii tB/n})^n,
\end{equation}
the question is whether $P_n(t)x\to e^{-\ii t C}x$ locally uniformly
for every $x\in\HH$. See Johnson and Lapidus \cite[Problem 11.3.9]{JL},
Exner, Neidhardt and Zagrebnov \cite[Sections 1 and 2]{ENZ}, and
Zagrebnov, Neidhardt and Ichinose \cite[Remark 13.3.1 and Notes to Section 13.3]{ZNI}.

Two positive results delimit the problem. If the operator sum on
$\DD(A)\cap\DD(B)$ is essentially self-adjoint, the classical product
formula applies \cite[Section 13.1]{ZNI}. Without this assumption,
Exner, Neidhardt and Zagrebnov \cite[Theorem 2.2]{ENZ} proved, in the
separable case, that for every $T>0$ and $x\in\HH$,
\begin{equation}\label{eq:time}
 \lim_{n\to\infty}\int_{-T}^{T}
 \norm{P_n(t)x-e^{-\ii t C}x}^2\,\dd t=0 .
\end{equation}
In particular every subsequence admits a further subsequence converging
strongly at almost every time, by a diagonal argument on a dense set.
We show that the full sequence can diverge at \emph{every} nonzero time,
even for a single scalar observation chosen in advance.

\subsection{What the products can converge to}

A finite real splitting is a word
\begin{equation}\label{eq:word}
 W_n(t)=\left(\prod_{j=1}^{r} e^{-\ii a_jtX_j/n}\right)^n,\qquad
 X_j\in\{A,B\},\quad a_j\in\RR,\qquad
 \sum_{X_j=A}a_j=\sum_{X_j=B}a_j=1 .
\end{equation}
The factors are written from left to right. The word is fixed as $n$
varies. For a closed symmetric operator $S$ let $\mathcal E(S)$ denote
its self-adjoint extensions in the original Hilbert space.

\begin{theorem}\label{thm:main}
There are strictly positive self-adjoint operators $A,B$ on
$\ell^2(\NN_0)$ with compact resolvent and $\DD(A)=\DD(B)$ such that
the following statements hold.
\begin{enumerate}
\item The finite sequences are an invariant operator core for each
summand and consist of entire analytic vectors for each. The operator
$A+B$ is closed with deficiency indices $(1,1)$ and Friedrichs extension $C$.
\item For every $t\ne0$ and every $x,y\ne0$ the sequence
$\ip{y}{P_n(t)x}$ fails to converge. For each such $t$ and $x$ the
orbit $\{P_n(t)x:n\ge1\}$ is not relatively compact in norm.
These conclusions hold also in the reverse order and for both Strang splittings.
\item For every word \eqref{eq:word} and every $t\ne0$ the strong
operator cluster set of $(W_n(t))_{n\ge1}$ is
\begin{equation}\label{eq:allT}
 \big\{e^{-\ii tT}: T\in\mathcal E(A+B)\big\}.
\end{equation}
On each $x\ne0$ the set in \eqref{eq:allT} gives a continuum of distinct
norm limits.
\end{enumerate}
\end{theorem}

A subsequence realizing an extension works on the entire space. It can
depend on the word, the extension and the observation time. For example,
the step counts in \eqref{eq:select} grow at a rate proportional to
$|t|$ on each spectral scale. For the ordinary product, any fixed
subsequence converging throughout an interval must give the Friedrichs
evolution there, provided its limit is strongly continuous. This follows
from \eqref{eq:time} and continuity. For a fixed time, the exceptional
step counts are very sparse in our example. One can delete a set $N$ with
$\sum_{n\in N}n^{-\alpha}<\infty$ for every $\alpha>0$ and obtain
strong convergence to $e^{-\ii tC}$ on the complement. We describe all
weak operator limits as well. In addition to \eqref{eq:allT} one obtains
compressions of evolutions in a space with one extra dimension.

The simplest example of the obstruction uses just one reflection.
Section~\ref{sec:reflection} gives it before the proof of
Theorem~\ref{thm:main}. A phase of $-1$ at a high site restores the sign
lost in a reflection. A rotation of order $1/n$ into that site then
accumulates over $n$ steps. For equal operator domains we distribute the
couplings of a Jacobi matrix between finite blocks of the two summands.
At a resonant step count the last relevant site imposes an effective
boundary condition on the preceding sites. For a fixed word and time,
varying the integer step count alone selects the extension. The theory of
Jacobi matrices, their self-adjoint extensions and finite approximations
has a classical formulation in terms of the moment problem
\cite{Simon}. We give the needed boundary and convergence arguments
directly.

In one regime the resonant site disappears in the limit. In another it
retains a nonzero amplitude. The latter regime is important for part 2
of Theorem~\ref{thm:main}. Distinguishing two operators on each input
does not by itself distinguish their values under a prescribed linear
functional. We prove scalar separation using the exact spacing of the
boundary parameters attainable with integer step counts, followed by a
Fourier inversion argument.

\subsection{Which modifications restore convergence?}

For $r\ge2$ nonnegative self-adjoint operators $A_1,\ldots,A_r$, put
\[
 Q=\bigcap_j\DD(A_j^{1/2}),\qquad \HH_0=\overline Q,\qquad
 C=\mathop{\dotplus}_{j=1}^{r} A_j
\]
where the last symbol denotes the operator in $\HH_0$ associated with
the sum of the forms. We call a formula \emph{universal} if for every
such tuple the products applied to each $x\in\HH_0$ converge in norm
to $e^{-\ii tC}x$, uniformly for $0\le t\le T$ for every finite $T$.
For step size $h=t/n>0$, a cutoff $\delta_j>0$ keeps $e^{-\ii h\lambda}$
on $h\lambda\le\delta_j$. Above the cutoff the multiplier for each
factor is chosen independently from the list
\begin{equation}\label{eq:rules}
 e^{-\ii hb_j}\quad (b_j\ge0\ \text{fixed}),\qquad
 e^{-\ii\delta_j},\qquad 0.
\end{equation}
We call the three rules replacement, clipping and deletion, respectively.
Write $U_j(h)$ for the resulting function of $A_j$. At $h=0$ all
factors are the identity. The value $\delta_j=\infty$ keeps all energies.

\begin{theorem}\label{thm:cut}
For each choice in \eqref{eq:rules}, the formula
\[
 \big(U_r(t/n)\cdots U_1(t/n)\big)^n x\longrightarrow e^{-\ii tC}x
\]
is universal if and only if $\sum_j\delta_j<2\pi$.
At or above $2\pi$ there are strictly positive operators with common
form domain and compact resolvent and a unit vector $u$ such that, for
every $t>0$, the matrix element against $e^{-\ii t C}u$ has 0 and 1
as cluster values. This example works simultaneously for all contractive
choices of the multipliers above the cutoffs.
\end{theorem}

Ichinose \cite[Theorem 1 and Remarks 2--3, p.~587]{Ich} proved the
two-factor replacement formula for a common $\delta<\pi/2$ and asked
about larger angles and clipping. Theorem~\ref{thm:cut} gives the
sharp interval $0<\delta<\pi$ for both rules. For lower bounds $\gamma_j$
in place of zero, apply the result to $A_j-\gamma_j I$ and restore
the scalar phases. This places the threshold at $\gamma_j+\delta_j/h$.
The opposite sign of the exponents follows on passing to the conjugate
Hilbert space.

There is already a useful asymmetric range in \cite[Theorem 4.7]{ENZ}.
When $Q$ is dense, that theorem covers clipping, deletion and replacement
by zero energy for $\delta_A\le\pi/2$ and $\delta_B\le\pi$, since the
first symbol has nonnegative real part and both have nonpositive
imaginary part. The total-angle condition allows both angles to exceed
$\pi/2$, and even one angle to exceed $\pi$.

A Borel function $\phi$ on $[0,\infty)$ is admissible if
$\abs{\phi}\le1$, $\phi(0)=1$ and $\phi'(0+)=-\ii$
\cite[Definition 4.1]{ENZ}.

\begin{theorem}\label{thm:mult}
For an admissible $\phi$ with $\im\phi\le0$ the formula
\[
 \big(\phi(tA/n)\phi(tB/n)\big)^n x\longrightarrow e^{-\ii tC}x
\]
is universal if and only if, for some $K<\infty$,
\begin{equation}\label{eq:cay}
 \abs{1-\phi(s)}\le K s\abs{1+\phi(s)}\qquad (s>0).
\end{equation}
Sufficiency holds for two possibly different admissible functions
with nonpositive imaginary parts satisfying \eqref{eq:cay} separately.
\end{theorem}

Theorem~4.7 of \cite{ENZ} assumes that both imaginary parts are
nonpositive and that the first real part is nonnegative. It permits
the second multiplier to take the value $-1$. Our necessity assertion
is for a \emph{common} multiplier. In that case the criterion extends
into the left half-plane and measures the speed at which the multiplier
can approach $-1$. The imaginary resolvent $(1+\ii s)^{-1}$ of the
Lapidus product formula \cite{Lapidus} satisfies \eqref{eq:cay}.
See also \cite[Corollary 13.3.20]{ZNI}.
The unitary Cayley step $(1-\ii s/2)/(1+\ii s/2)$ gives equality
with $K=1/2$. For $\phi=e^{-\ii\theta}$ with $0\le\theta\le\pi$ the
test reads $\tan(\theta(s)/2)\le Ks$. Thus
$\theta(s)=2\arctan(s/2+s^2)$ fails even though it never reaches $\pi$.

Two questions in \cite[Section 5(ii)--(iii)]{ENZ} concern the reach of
the unmodified hypotheses on the functions. The inclusion
$\DD(B^{1/2})\subseteq\DD(A^{1/2})$ proposed there does not suffice
for general admissible factors, by Theorem~\ref{thm:main} with equality
of the form domains. The very same example gives a failing pair of
holomorphic Kato functions in the sense of \cite[Definition 3.1]{ENZ}. We
take both functions to be $z\mapsto e^{-z}$ on the right half-plane
and evaluate their continuous boundary values on the imaginary axis.

\begin{theorem}\label{thm:moving}
Use a common cutoff $\delta_n>0$ for two factors. For replacement
or clipping, allowing either choice in each factor, universality is
equivalent to
\[
 n\delta_n\to\infty,\qquad \limsup_n\delta_n<\pi.
\]
For deletion in both factors it is equivalent to
\[
 \liminf_n\delta_n>0,\qquad \limsup_n\delta_n<\pi.
\]
If $\limsup_n\delta_n\ge\pi$, there is an example with equal form
domains and a unit vector $u$ for which the norm cluster set at $t=1$
contains $\{e^{\ii s}u:s\in\RR\}$.
\end{theorem}

The proofs of Theorems~\ref{thm:cut}--\ref{thm:moving} share two
ingredients. For convergence we control the intermediate vectors of a
single resolvent step. For sharpness we use the reflection of
Section~\ref{sec:reflection}. A nearly resonant site can change the
limiting phase even when its final amplitude tends to zero.

\subsection{Scope and conventions}

The counterexamples concern fixed generators of unitary groups.
Kurtz and Pierre \cite{KP} used linear $m$-accretive operators
with nondense domains in the setting of nonlinear semigroup theory.
Canzi and Guerra \cite{CG} showed on a Banach space that generation
by the sum alone need not ensure stability of the products.
A product with a projection at each
step occurs in the counterexample of Matolcsi and Shvidkoy \cite{MS}.
The stability of every real word in \eqref{eq:word} is automatic here.
For results on rates under energy and commutator hypotheses see
Becker, Galke, van Luijk and Salzmann \cite{BGSL}.
Appendix~\ref{app:small} treats arbitrarily small positive form
perturbations and relates the example to the time-dependent splitting
problem of Vuillermot and Wreszinski \cite{VW}.

For the role of time-averaged convergence in the composition of
boundary conditions see Asorey, Facchi, Marmo and Pascazio
\cite[Section 2]{AFMP}. Haga and Maitra \cite[Section 6.2]{HM}
use \eqref{eq:time} for time slicing with a choice of boundary condition
in the kinetic term. Our divergence results concern abstract operators
on sequence space. The constructions use freedom to choose both
spectral representations.

Inner products are linear in the second variable and $xy^*z=x\ip{y}{z}$.
We use the following spectral calculus fact throughout. For self-adjoint
operators, strong convergence of the resolvents at all nonreal parameters
to the resolvents of a self-adjoint operator gives strong convergence of
the unitary groups, locally uniformly in time. Indeed the resolvent
algebra gives convergence for continuous functions vanishing at infinity.
For a fixed vector, a compact spectral cutoff approaching the identity
for the limit then approximates that vector for the sequence as well.
The cutoff exponentials on a compact time interval form a compact set in
the uniform norm. This proof also works on an embedded subspace when
the resolvents on its inputs converge to the embedded resolvents of a
self-adjoint operator there.

\section{One reflection and a resonant phase}\label{sec:reflection}

Here is a short counterexample to convergence at time 1. The two
generators are unitarily equivalent. Their resolvents differ by an
operator of rank at most two.

\begin{proposition}\label{prop:short}
There are strictly positive $A,B$ with compact resolvent and common form
domain, and a unit eigenvector $u$ of $C$, such that both $e^{-\ii C}u$
and $-e^{-\ii C}u$ are norm cluster points of $P_n(1)u$.
\end{proposition}

We isolate the calculation needed also in Section~\ref{sec:mult}.
Let $D=\diag(\lambda_0,\lambda_1,\ldots)$ on $\ell^2(\NN_0)$ with its
maximal domain, where $0\le\lambda_0<\lambda_1<\cdots\to\infty$. Set
\begin{equation}\label{eq:refl}
 u=u_0 e_0+\sum_{k\ge1}p_ke_k,\quad R=I-2uu^*,\quad A=D,\quad B=RDR,
\end{equation}
where $p_k\ge0$, $\norm{u}=1$, $u_0>0$ and
$m=\norm{D^{1/2}u}^2<\infty$. The reflection preserves the form domain.
Since $Ru=-u$, polarization gives, for each form vector $y$,
\[
 q_C(y,u)=q_D((I-R)y,u)=2m\ip{y}{u},\qquad Cu=2mu.
\]
For an exact exponential step, putting $E=e^{-\ii D/n}$ gives
$P_n(1)=(-ER)^{2n}$. We allow a more general diagonal step below.

\begin{lemma}[Two-dimensional reduction]\label{lem:pair}
Let $n=n_k\to\infty$, $L=1+\lambda_{k-1}$, $p=p_k$, and suppose
\begin{equation}\label{eq:scales}
 L=o(\sqrt n),\qquad p=O(n^{-1/2}),\qquad
 n\Big(\sum_{j>k}p_j^2\Big)^{1/2}=o(1).
\end{equation}
Let $X,Y$ be diagonal contractions whose entries on sites $j<k$ equal
$e^{-\ii\lambda_j/n}+o(1/n)$ uniformly, and whose entries at $k$ are
both $z$. Let $v$ be the normalized part of $u$ below $k$,
$m_v=\ip{v}{Dv}$ and $e=e_k$. In the basis $(v,e)$ the vector
$(XRYR)^n u$ equals, up to an error tending to zero in norm,
\begin{equation}\label{eq:pair}
 e^{-2\ii m_v}T^{2n}\binom10,\qquad
 T=\begin{pmatrix}c&s\\-qs&qc\end{pmatrix},
 \quad
 \begin{aligned}
 c&=1-2p^2,\quad s=2p\sqrt{1-p^2},\\
 q&=-ze^{\ii m_v/n}.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
For $w=\sqrt{1-p^2}\,v+pe$, one has
$\norm{w-u}=O((\sum_{j>k}p_j^2)^{1/2})$.
Replacing $R$ by $R_w=I-2ww^*$ costs at most $8n\norm{w-u}$ by
telescoping contractions. Replacing the input by $v$ costs $o(1)$.
The first $k+1$ sites are now invariant. Replacing both lower diagonals
by the exact exponentials costs $o(1)$ after powering. Thus the product
reduces to $(e^{-\ii D_</n}J_p)^{2n}$, where $D_<$ is $D$ below $k$
extended by zero at $k$, and $J_p=-(I_{<k}\oplus z)R_w$.

Write $M=\operatorname{span}(v,e)$, and let $D'$ be the block diagonal
part of $D_<$ relative to $M\oplus M^\perp$. The omitted block
$Y_0=D_<-D'$ couples $v$ only to $M^\perp$. At $p=0$, $J_0$ acts as
$+1$ on $v$ and $-1$ on $M^\perp$, so $Y_0J_0+J_0Y_0=0$. In the
difference of the \emph{squared} steps the linear term is
\[
 -\frac{\ii}{n}(Y_0J_p+J_pY_0)J_p=O(pL/n).
\]
The quadratic remainder is $O(L^2/n^2)$ in operator norm, by the
spectral bound $\norm{e^{-\ii Z}-I+\ii Z}\le\norm Z^2/2$ for bounded
self-adjoint $Z$. Replacing $D_<$ by $D'$ thus costs $o(1)$ over the
$n$ squares. The step now preserves $M$, where it is $e^{-\ii m_v/n}T$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:short}]
Take $n_1=100$, $n_{k+1}=n_k^4$ and
\[
 \lambda_k=\pi n_k+1,\qquad
 p_k=\begin{cases}\pi/(4n_k)& k\ \text{odd},\\0& k\ \text{even}.\end{cases}
\]
Set $u_0^2=1-\sum p_k^2$ and
$\lambda_0=(1-\sum\lambda_kp_k^2)/u_0^2$, so $m=1$.
The sums are over $k\ge1$ and $\sum\lambda_kp_k^2<1/10$, giving
$0<\lambda_0<1$. Conditions \eqref{eq:scales} hold.
At $n=n_k$, $z=-e^{-\ii/n}$, hence
$q=e^{\ii(m_v-1)/n}$. Replacing $q$ by 1 costs at most
$2|m_v-1|\to0$ in the power. The resulting matrix is a rotation
through $-2\arcsin p_k$. After $2n_k$ steps the angle is zero for even
$k$ and tends to $-\pi$ for odd $k$. Since $v\to u$, this proves the claim.
\end{proof}

Here $u\notin\DD(D)$, and $\DD(A)\cap\DD(B)=\DD(D)\cap u^\perp$.
To obtain the same operator domain we replace the single reflection by
a sequence of adjacent couplings. Each summand will act in blocks of
size at most three.

\section{A closed Jacobi sum and its boundary values}\label{sec:jacobi}

\subsection{The two summands}

Use the coordinate basis of $\HH=\ell^2(\NN_0)$. In this construction set
\[
 d_0=16,\qquad d_{j+1}=d_j^8,\qquad b_j=2d_j,\qquad D=\diag(d_j).
\]
Let $V=\diag(v_0,\ldots,v_4,0,\ldots)$ with $0\le v_j\le1$.
Only the last assertion about exclusion of additional strong limits
will require a choice of these five entries. Let $H$ be the formal
Jacobi matrix with diagonal $d_j+v_j$ and edge $b_j$ joining sites
$j,j+1$. The real solution of $Hp=0$, $p_0=1$, is given by
\begin{equation}\label{eq:p}
 p_{j+1}=-\tfrac12(1+v_j/d_j)p_j-(d_{j-1}/d_j)p_{j-1},
\end{equation}
with the last term omitted at $j=0$. Induction gives
\begin{equation}\label{eq:ratio}
 \tfrac13\le -p_{j+1}/p_j\le\tfrac9{16}.
\end{equation}
Indeed $d_{j-1}/d_j\le1/4096$ and the contribution of the preceding
ratio to $-p_{j+1}/p_j$ is between $-3/4096$ and 0. In particular
$p\in\HH$.

Define $A,B$ with diagonal $D+V$ and edges
\[
 A_{j,j+1}=(1-c_j)b_j,\qquad B_{j,j+1}=(1+c_j)b_j
\]
and the transpose entries equal. Take $c_{3l}=-1$, $c_{3l+1}=1$.
For $k\ge1$ divisible by 3 set
\begin{equation}\label{eq:choices}
 c_{k-1}=
 \begin{cases}
 1& k=6l,\\
 \min(1,|p_k|/r_l)& k=6l+3,
 \end{cases}
\end{equation}
where $(r_l)_{l\ge0}$ enumerates the positive rationals with infinite
repetitions. Two features will matter. On the first subsequence
$|p_k|/c_{k-1}\to0$. On the second this ratio has every positive real
as a cluster value.

\begin{lemma}\label{lem:domains}
The self-adjoint block sums $A,B$ have the properties in
Theorem~\ref{thm:main}(1). More precisely,
\[
 \DD(A)=\DD(B)=\DD(D),\qquad
 S=(A+B)/2=H|_{\DD(D)},\qquad F=C/2
\]
with $F$ the Friedrichs extension of $S$ and $\ker S^*=\CC p$.
\end{lemma}
\begin{proof}
Each matrix decomposes into blocks of size at most three, since one
edge in every three vanishes. For $X=A,B$, scaling both sides by
$D^{-1/2}$ gives a deviation from identity with absolute row sums
at most $1/16+8d_0^{-7/2}$. Hence on each block
\begin{equation}\label{eq:forms}
 (7/8)D\le X\le (9/8)D .
\end{equation}
The entries of the block $XD^{-1}$ are bounded by 4 and its determinant
is at least $(7/8)^3$. The block inverses have uniformly bounded norm.
Summing over the blocks gives equality of the operator domains.
Inequality \eqref{eq:forms} gives the common form domain
$\DD(D^{1/2})$ and compact resolvents. Each finite sequence lies in
a finite-dimensional invariant space for each individual operator.
Truncation by whole blocks gives the operator core assertion.

For the forward shift $U$, on all of $\HH$,
\[
 SD^{-1}=I+2U+E,\qquad \norm E\le 1/16+2/4096 .
\]
The error consists of $VD^{-1}$ and the backward weighted shift.
Since $\norm{(I+2U)x}\ge\norm x$, $SD^{-1}$ is bounded below. Thus
$S$ is closed with closed range and the finite sequences are a core.
Its adjoint acts by the formal Jacobi expression on all vectors for
which that expression is square summable, as follows by testing on the
core. This proves the kernel assertion by \eqref{eq:p}. The domination
in \eqref{eq:forms} gives a common form core of finite sequences, so the
Friedrichs extension is $F$.

Every $u\in\DD(S^*)$ has a unique decomposition $u=f+\alpha p$ with
$f=F^{-1}S^*u\in\DD(F)$. Define $\beta(f)=\ip{p}{Ff}$. Since
$\ran S=p^\perp$ we have
\[
 \DD(S)=\{f\in\DD(F):\beta(f)=0\},\qquad S^*(f+\alpha p)=Ff.
\]
The boundary form on $f+\alpha p,g+\alpha' p$ equals
$\bar\alpha\beta(g)-\overline{\beta(f)}\alpha'$. The boundary map
onto $(\alpha,\beta(f))\in\CC^2$ is surjective, with kernel $\DD(S)$.
The self-orthogonal lines of this form give all self-adjoint extensions
\begin{equation}\label{eq:boundary}
 T_s=S^*|_{\beta(f)=s\alpha}\quad(s\in\RR),\qquad
 T_\infty=F\quad(\alpha=0).
\end{equation}
For nonreal $z$, solving $(S^*-z)u=0$ leaves precisely the free
coordinate $\alpha$. This gives indices $(1,1)$ for $S$ and for $2S$.
\end{proof}

\subsection{One extra coordinate}

Write $\ext=\RR\cup\{\infty\}$ with its one-point compactification
topology. For $z\notin\RR$ put
\begin{equation}\label{eq:weyl}
 R(z)=(F-z)^{-1},\qquad h_z=p+zR(z)p,\qquad M(z)=z\ip{p}{h_z}.
\end{equation}
Thus $\im M(z)=(\im z)\norm{h_z}^2$, by the spectral theorem.
Solving the boundary equation gives
\begin{equation}\label{eq:Ts}
 (T_s-z)^{-1}=R(z)+\frac{h_z h_{\bar z}^*}{s-M(z)} .
\end{equation}
Indeed a solution with input $x$ is $R(z)x+\alpha h_z$, with
$\beta(R(z)x)=\ip{h_{\bar z}}x$ and $\beta(zR(z)p)=M(z)$.
The correction in \eqref{eq:Ts} is zero at $s=\infty$.

For $\rho>0$ and $a\in\RR$ define an operator in $\HH\oplus\CC$ by
\begin{equation}\label{eq:K}
 K_{\rho,a}(f+\alpha p,\rho\alpha)
   =(Ff,\rho a\alpha-\beta(f)/\rho),\qquad
 f\in\DD(F),\quad\alpha\in\CC .
\end{equation}
Its domain is dense and the last row cancels the boundary form of $S^*$.
Solving the two equations gives the bounded inverse
\begin{equation}\label{eq:Kres}
 (K_{\rho,a}-z)^{-1}
 =\begin{pmatrix}R(z)&0\\0&0\end{pmatrix}
 +\frac{\binom{h_z}{\rho}\binom{h_{\bar z}}{\rho}^*}{\rho^2(a-z)-M(z)} .
\end{equation}
The denominator has imaginary part $-(\rho^2+\norm{h_z}^2)\im z$.
This proves self-adjointness and compactness of the resolvent.

Let $H_k$ and $p^{(k)}$ be the restrictions of $H$ and $p$
to sites $0,\ldots,k-1$. The zero-energy equation for $p$ has just
one missing term after this truncation. Put
\begin{equation}\label{eq:gamma}
 g_k=H_kp^{(k)}=-b_{k-1}p_k e_{k-1},\qquad
 \Gamma_k=\ip{p^{(k)}}{g_k}.
\end{equation}
The finite matrix to be produced by the splitting is
\begin{equation}\label{eq:L}
 L_k(\rho,\delta)=
 \begin{pmatrix}H_k&-g_k/\rho\\-g_k^*/\rho&\delta\end{pmatrix}.
\end{equation}
Use subscripts $k$ on $R,h,M$ for their versions with $H_k,p^{(k)}$.
Schur complementation gives the first column of blocks of
$(L_k-z)^{-1}$ as
\begin{equation}\label{eq:schur}
 \binom{R_k(z)}0+
 \binom{h_{k,z}}{\rho}
 \frac{h_{k,\bar z}^*}{\rho^2(\delta-z)-\Gamma_k-M_k(z)} .
\end{equation}
Here $R_k(z)g_k=h_{k,z}$ and
$g_k^*R_k(z)g_k=\Gamma_k+M_k(z)$. The full resolvent is
\eqref{eq:Kres} in finite dimension with $a=\delta-\Gamma_k/\rho^2$.
The denominator of \eqref{eq:schur} explains the two parameters we
will tune. The quantity $\rho^2\delta-\Gamma_k$ replaces the boundary
parameter $s$ of \eqref{eq:Ts}, while the coefficient $-\rho^2$ of
$z$ records how much of the last coordinate survives.

\begin{lemma}\label{lem:limits}
Take $\rho_k>0$, $\delta_k\in\RR$.
\begin{enumerate}
\item If $\rho_k\to0$ and $\rho_k^2\delta_k-\Gamma_k\to s\in\ext$,
then $L_k(\rho_k,\delta_k)$ converges in strong resolvent sense to $T_s$
when the final site is $e_k$ and the matrix is extended by zero.
The same holds with limit $F$ if $\rho_k\to\infty$.
\item If $\rho_k\to\rho\in(0,\infty)$ and
$\delta_k-\Gamma_k/\rho_k^2\to a\in\RR$, then, identifying the last
site with the extra copy of $\CC$, the strong resolvent limit in
$\HH\oplus\CC$ is $K_{\rho,a}$. If the latter real parameter tends
to infinity in modulus, the interpretation of part 1 gives limit $F$.
\end{enumerate}
\end{lemma}
\begin{proof}
With zero extension of the finite resolvents, $R_k(z)\to R(z)$ strongly.
At $-1$ the finite solution is the orthogonal projection of the full
solution in the form inner product of $F+1$. The finite sequences are
form dense. For nonreal $z$ apply continuous functional calculus to
these extended inverses at $-1$ using the function
$u\mapsto u/(1-(1+z)u)$, which vanishes at zero. Thus
$h_{k,z}\to h_z$ in norm and $M_k(z)\to M(z)$.

Formula \eqref{eq:schur} now suffices on fixed finite inputs in part 1.
For $\rho_k\to\infty$ use the lower bound $\rho_k^2|\im z|$ for the
modulus of the denominator. For part 2 use the full resolvent or, for
a divergent real parameter, \eqref{eq:schur}. Uniform resolvent bounds
give convergence on all inputs.
\end{proof}

\section{How the step count selects an extension}\label{sec:res}

Fix a word \eqref{eq:word}. We take $t>0$. For the constructed real
operators complex conjugation gives negative times. Set
\begin{equation}\label{eq:gam}
 u_j=\sum_{i<j}a_i,\qquad
 \sigma_j=\begin{cases}-1& X_j=A,\\1&X_j=B,\end{cases}
 \qquad
 \gamma_m=\frac12\sum_{j=1}^r\sigma_j
        \int_{u_j}^{u_j+a_j}e^{\ii\pi m v}\,\dd v .
\end{equation}

\begin{lemma}\label{lem:word}
Some integer $m\ge1$ has $\gamma_m\ne0$, and $\gamma_m=O(1/m)$.
For $AB$ and $A/2,B,A/2$ respectively the first coefficients are
$-2\ii/\pi$ and $-2/\pi$.
\end{lemma}
\begin{proof}
On the circle of length 2 count oriented passages of the intervals
from $u_j$ to $u_j+a_j$, counting decreasing intervals negatively
and including multiplicities. The total is 1 almost everywhere since
the path starts at 0 and ends at 2. With weights $\sigma_j$ this
integer changes by an even number. The resulting real step function
is therefore nonzero almost everywhere. Its mean is zero by
\eqref{eq:word}. Fourier uniqueness gives a nonzero positive mode.
Integration gives the bound and the two stated values.
\end{proof}

Choose $k$ large, $n\ge1$ and $m\ge1$, and write
\begin{equation}\label{eq:detune}
 D_-=d_{k-1},\qquad \delta=d_k-\pi m n/t,\qquad
 \rho_{k,m}=\frac{|p_k|}{|c_{k-1}\gamma_m|}\quad(\gamma_m\ne0).
\end{equation}
We first work near a full turn of the high phase. The estimates allow
$m$ to vary, which will be useful in Appendix~\ref{app:limits}.

\begin{lemma}[Resonant step]\label{lem:res}
Suppose $D_-^6\le n<d_k^6$ and $|\delta|\le D_-^{5/2}$. For
$\gamma_m\ne0$, on inputs supported on sites $0,\ldots,k$,
$W_n(t)$ differs in operator norm by $o(1)$ from
\begin{equation}\label{eq:effective}
 J_k e^{-2\ii t L_k(\rho_{k,m},\delta)}J_k^* ,
\end{equation}
where $J_k$ multiplies $e_k$ by a phase and fixes the other sites.
For $\gamma_m=0$ the analogous matrix is $H_k\oplus\delta$.
\end{lemma}

\begin{proof}
We first bound the effect of cutting the edge $(k,k+1)$ in both
generators. This estimate uses only the window for $n$. In a block
crossing the cut write the diagonal blocks as $X_-,X_+$ and the upper
right block as $V_0$. We have
\[
 \norm{X_-}+\norm{V_0}=O(d_k),\qquad \norm{X_+^{-1}}=O(1/d_{k+1})
\]
by the entries and \eqref{eq:forms}. For a unit input on the low side,
let $x(s),y(s)$ be the two components during this factor. Then
\[
 y(s)=-\ii\int_0^s e^{-\ii(s-v)X_+}V_0^*x(v)\,\dd v,
 \qquad \norm{x'(s)}=O(d_k).
\]
Integrating by parts, for $|s|\le |a_j|t/n$ we obtain
$\norm{y(s)}=O((1+d_k/n)d_k/d_{k+1})$. The low error is at most
$|s|\,\norm{V_0}\sup\norm{y}$ by variation of constants.
Telescoping against the cut factors, which keep the input on the low
side, costs in total
\begin{equation}\label{eq:tail}
 O\left(n(1+d_k/n)^2d_k/d_{k+1}\right)=o(1).
\end{equation}

On the first $k+1$ sites write the cut generator of factor $j$ as
$d_k P+Y_j$, where $P=e_ke_k^*$ and $\norm{Y_j}=O(D_-)$.
The factor equals
\[
 \exp\{-\ii a_j[\pi mP+(t/n)(Y_j+\delta P)]\}.
\]
Expand the product of these factors to first order in $t/n$. Two
applications of the integral formula for the derivative of the
exponential bound the remainder by $O((D_-+|\delta|)^2/n^2)$ uniformly
in $m$, since all unperturbed phases are unitary. The product at order
zero is $I$. The diagonal blocks of the first-order term are
$-2\ii t H_k/n$ and $-2\ii t\delta/n$. In the upper right block the
only entry is at $(k-1,k)$. Its value is
\begin{align*}
 &-\frac{\ii t}n b_{k-1}\sum_j(1+\sigma_j c_{k-1})
       \int_{u_j}^{u_j+a_j} e^{-\ii\pi m(2-v)}\,\dd v\\
 &\hspace{30mm}=-\frac{2\ii t}n b_{k-1}c_{k-1}\gamma_m .
\end{align*}
Indeed the portion to the right of the insertion acts on the high
site for signed length $2-v$. The unweighted integrals sum to zero.
The full first-order term is skew-adjoint. From \eqref{eq:gamma} and
\eqref{eq:L}, the upper entry of $L_k$ is $b_{k-1}p_k/\rho_{k,m}$,
so a phase on $e_k$ gives precisely the required coefficient.
The effective matrix has norm $O(D_-+|\delta|)$. Replacing the step by
the corresponding exponential and powering costs $O(D_-^5/n)=o(1)$.
\end{proof}

\begin{proposition}\label{prop:attain}
For every $v_0,\ldots,v_4\in[0,1]$, every word \eqref{eq:word} and
every $t\ne0$, the strong operator cluster set contains
\eqref{eq:allT}. Its action on each nonzero vector contains a
nontrivial continuum.
\end{proposition}
\begin{proof}
Fix $m$ from Lemma~\ref{lem:word} and take $k=6l$. Then
$\rho_k=\rho_{k,m}\to0$. For $s\in\RR$ choose
\begin{equation}\label{eq:select}
 n_k=\round\left[
 \frac{t}{\pi m}\left(d_k-\frac{\Gamma_k+s}{\rho_k^2}\right)\right].
\end{equation}
By \eqref{eq:ratio}, $|p_{k-1}/p_k|\le3$ and $|p_k|^{-2}\le9^k$.
Thus the target detuning is $O_s(D_-)$ and $n_k\asymp d_k$.
Rounding leaves
\[
 |\rho_k^2\delta-\Gamma_k-s|\le\frac{\pi m}{2t}\rho_k^2\longrightarrow0 .
\]
Lemmas~\ref{lem:limits} and \ref{lem:res} give
$W_{n_k}(t)\to e^{-2\ii tT_s}$ strongly, since $J_k,J_k^*\to I$
strongly. Letting $s\to\infty$ in \eqref{eq:Ts} and diagonalizing
on a countable dense set gives $F$ as well.

For separation define $p(z)$ by $Hp(z)=zp(z)$, $p_0(z)=1$.
The recurrence gives
\begin{equation}\label{eq:entire}
 |p_j(z)|\le(3/4)^j\prod_{l<j}(1+|z|/d_l).
\end{equation}
Indeed on dividing the recurrence by $(3/4)^{j+1}$, the two coefficients
for the normalized sequence are bounded by
$(2/3)(1+1/16+|z|/d_j)$ and $(16/9)/4096$.
This proves the estimate by induction and gives an entire $\HH$-valued
function. For $x\in\HH$ let $f_x(z)=\ip{p(\bar z)}x$. Then
\[
 \log^+|f_x(z)|=O_x(1+\log^2(2+|z|)).
\]
For this bound split the product at the first $d_l>|z|$ and use at
least geometric growth. If $x\ne0$, $f_x$ is not identically zero,
because $F$ has compact resolvent and each of its eigenvectors is
proportional to $p(\lambda)$ at its eigenvalue $\lambda$.

For real $\lambda$, $p(\lambda)\in\ker(S^*-\lambda)$ and hence belongs
to some $T_s$ by the boundary form. If all $e^{-2\ii tT_s}x$ were the
same vector $y$, evaluation on these eigenvectors would give
$f_y(z)=e^{-2\ii tz}f_x(z)$ by analytic continuation. On the half of
$|z|=R$ with $t\im z>0$ this gives
$\log|f_x(z)|\le O(\log^2 R)-2|t\im z|$. On the other half use
\eqref{eq:entire}. The circular average tends to $-\infty$, contradicting
Jensen's formula after removing any zero at the origin.
Finally $s\mapsto e^{-2\ii tT_s}x$ is continuous on the compact connected
space $\ext$ by \eqref{eq:Ts}. Its image is therefore a nontrivial continuum.
\end{proof}

\section{Divergence under every scalar observation}\label{sec:scalar}

We now use $k=6l+3$ in \eqref{eq:choices}. At these sites we can keep
the last coordinate visible in the resolvent limit. Fix $t>0$ and
write $\tau=2t$, $Jx=(x,0)$ and $e_*=(0,1)\in\HH\oplus\CC$.

\begin{lemma}\label{lem:lattice}
Suppose $\gamma_m\ne0$ for a fixed $m\ge1$. For every $\rho>0$ there
are indices $k\to\infty$, step counts $n_k\to\infty$ and $a_0\in\RR$
such that for each fixed $j\in\ZZ$, putting $a=a_0+2\pi mj/\tau$, we have
\begin{align}
 W_{n_k-j}(t)x &\rightharpoonup J^*e^{-\ii\tau K_{\rho,a}}Jx,
 \label{eq:weak}\\
 \abs{\ip{e_k}{W_{n_k-j}(t)x}}&\longrightarrow
      \abs{\ip{e_*}{e^{-\ii\tau K_{\rho,a}}Jx}} \label{eq:aux}
\end{align}
for every $x\in\HH$.
\end{lemma}
\begin{proof}
Choose $k=6l+3$ with $\rho_k=\rho_{k,m}\to\rho$. Use \eqref{eq:select}
with $s=0$. Then $a_k=d_k-\pi mn_k/t-\Gamma_k/\rho_k^2$ is bounded.
Take a subsequence with $a_k\to a_0$. Subtracting $j$ steps shifts this
parameter by $\pi mj/t$. Lemma~\ref{lem:limits}(2) gives strong convergence
of the evolutions in the enlarged space. In Lemma~\ref{lem:res} the
extra coordinate is returned, up to a phase, to $e_k$. Its contribution
is weakly null. The other coordinates converge in norm on every fixed
finite input. Density and unitarity give both claims.
\end{proof}

\subsection{The integer spacing}

For $x\ne0$, consider either of the two functions of $v\ge0$
\begin{align}
 V_{\rho,a}(v)&=\ip{Jy}{e^{-\ii vK_{\rho,a}}Jx}
                     -\ip{y}{e^{-\ii vF}x}\qquad(y\ne0),\label{eq:obs}\\
 V_{\rho,a}(v)&=\ip{e_*}{e^{-\ii vK_{\rho,a}}Jx}.\label{eq:escape}
\end{align}
Suppose $\gamma_1\ne0$. If $\ip{y}{W_n(t)x}$ converges,
Proposition~\ref{prop:attain} determines its limit by taking the
Friedrichs extension. Then \eqref{eq:obs} vanishes at $v=\tau$ on the
lattice of Lemma~\ref{lem:lattice} for $m=1$. If the orbit of $x$ is
relatively compact, \eqref{eq:escape} vanishes on that lattice, since
coordinates along an orthonormal sequence vanish uniformly on compact
subsets of $\HH$.

For each $\rho$, the map $a\mapsto V_{\rho,a}(\tau)$ extends to
an entire function bounded by
$C\exp(\tau\max(0,\im a))$. Indeed
$K_{\rho,a}=K_{\rho,0}+a e_*e_*^*$. The bounded perturbation series
converges locally uniformly, and the derivative of the squared norm
of an evolving domain vector is bounded above by $2\max(0,\im a)$
times that norm squared. Moreover $V_{\rho,a}(\tau)\to0$ as real
$|a|\to\infty$. By \eqref{eq:Kres} the resolvents on $Jx$ converge to
$JR(z)x$, so the spectral cutoff argument of Section~\ref{sec:intro}
applies.

Divide this entire function by $e^{-\ii\tau(a-a_0)}-1$. All poles
are removable since the lattice spacing is exactly $2\pi/\tau$.
The quotient is bounded off fixed small disjoint disks about the zeros
by the growth estimate and periodicity of the denominator in $\re a$.
The maximum principle fills the disks. Liouville's theorem makes the
quotient constant, and real-axis decay gives zero. Under either
hypothesis we have proved, for the corresponding observation,
\begin{equation}\label{eq:vanish}
 V_{\rho,a}(\tau)=0\qquad(\rho>0,\ a\in\RR).
\end{equation}

\subsection{Recovering an interval from one time}

\begin{lemma}\label{lem:sep}
Neither observation \eqref{eq:obs} nor \eqref{eq:escape} satisfies
\eqref{eq:vanish} for any $\tau>0$.
\end{lemma}
\begin{proof}
Put $\epsilon=\rho^{-2}$ and $V_{\rho,a}=\epsilon^b U_{\epsilon,a}$,
where $b=1$ for \eqref{eq:obs} and $b=1/2$ for \eqref{eq:escape}.
By \eqref{eq:Kres}, for $\im z>0$,
\begin{align}
 \ii\int_0^\infty e^{\ii zv}U_{\epsilon,a}(v)\,\dd v
   &=\frac{G(z)}{a-z-\epsilon M(z)},\label{eq:transform}\\
 G(z)&=\ip{h_{\bar z}}x
 \begin{cases}
 \ip y{h_z}&\text{for \eqref{eq:obs}},\\
 1&\text{for \eqref{eq:escape}} .
 \end{cases}\notag
\end{align}
We use the two parameters separately. Averaging in $a$ creates
translations in the time variable. Averaging in $\epsilon$ makes a
subsequent Fourier inversion uniform down to $\epsilon=0$.

Take arbitrary $\psi\in C_c^\infty(0,\tau)$ and choose
$\chi\in C_c^\infty(1,2)$ with $\int\chi=1$. Average \eqref{eq:transform}
in $a$ against
$\phi(a)=(2\pi)^{-1}\int\psi(u)e^{\ii au}\,\dd u$ and in $\epsilon=rc$
against $\chi(c)\,\dd c$ for fixed $r>0$. For $\im w>0$ one has
\[
 \int_{\RR}\frac{\phi(a)}{a-w}\,\dd a
    =\ii\int\psi(u)e^{\ii wu}\,\dd u
\]
by Fourier inversion. Since $\im M(z)>0$, cancelling $\ii$ gives
the transform of the averaged $U$ as $G(z)B_r(z)$, with
\[
 B_r(z)=\iint\psi(u)\chi(c)e^{\ii uz+\ii urcM(z)}\,\dd u\,\dd c .
\]
For fixed $r$ the averages and the initial time integral are absolutely
integrable with damping $e^{-v}$ by unitarity. On $\im z=1$ we have
$G(z)=O((1+|z|)^2)$, while $B_r$ decreases faster than any inverse
power of $|z|$, uniformly in $r>0$. To see this change variables to
$(u,w)=(u,uc)$. Integrate by parts in $u$ at fixed $w$. The amplitude
$\psi(u)\chi(w/u)/u$ is smooth and compactly supported, and
$|e^{\ii rw M(z)}|\le1$ on its support.

Assume \eqref{eq:vanish}. Pointwise inversion for the continuous
average at $\tau$, followed by dominated convergence as $r\downarrow0$,
gives
\begin{equation}\label{eq:dist}
 0=\frac{1}{2\pi}\int_{\RR+\ii}e^{-\ii z\tau}G(z)
                   \int\psi(u)e^{\ii zu}\,\dd u\,\dd z .
\end{equation}
Thus the inverse transform of $G$ vanishes distributionally on
$(0,\tau)$, since $\psi(\tau-\cdot)$ ranges over all test functions
there. Here we invert on $\im z=1$, equivalently taking the ordinary
inverse transform in $\re z$ and multiplying by $e^v$.

To exploit positivity of $F$, divide each of the two factors of $G$ by
$z$. Each quotient is the Cauchy transform of a finite complex measure
supported on $[0,\infty)$. For instance with
$\mu=\ip p{E_F(\cdot)x}$ one obtains
\[
 \frac{\ip{h_{\bar z}}x}{z}
   =\int\frac{\dd\nu_1(\lambda)}{\lambda-z},
 \qquad \nu_1=\mu-\mu(\RR)\delta_0.
\]
The other quotient uses the same construction with $\ip y{E_F(\cdot)p}$,
or $\nu_2=-\delta_0$ in the case $1/z$.
Put $f_j(v)=\int e^{-\ii v\lambda}\,\dd\nu_j(\lambda)$.
The inverse transform of $G/z^2$ is zero on $v<0$ and by convolution is
\[
 D(v)=-v\int_0^1 f_1(uv)f_2((1-u)v)\,\dd u,\qquad v>0.
\]
The right side extends holomorphically to $\im v<0$, continuously up to
the real axis, by the spectral support. Equation~\eqref{eq:dist} says
$D''=0$ on $(0,\tau)$. Since $f_1(0)=0$, we have $D(v)=o(v)$ at $0^+$.
Thus the affine function vanishes. Schwarz reflection across the interval
and the identity theorem imply $D(v)=0$ for all $v>0$. Taking the
transform gives $G\equiv0$.

Finally, $p$ has nonzero component in every eigenspace of $F$.
Otherwise an eigenvector $f$ orthogonal to $p$ satisfies $\beta(f)=0$,
so $f\in\DD(S)$. At its eigenvalue $\lambda$ the identity
$(S^*-\lambda)p'(\lambda)=p(\lambda)$ follows by differentiating the
recurrence and using \eqref{eq:entire} and the maximal domain of $S^*$.
Pairing with $f$, proportional to $p(\lambda)$, is impossible.
The eigenvalues are simple and positive and $F$ has compact resolvent.
Taking residues in \eqref{eq:weyl} now shows that neither
$\ip{h_{\bar z}}x$ nor $\ip y{h_z}$ is identically zero for nonzero
inputs. This contradicts $G\equiv0$.
\end{proof}

This proves part 2 of Theorem~\ref{thm:main} for every word with
$\gamma_1\ne0$. Interchanging $A,B$ reverses the sign of $\gamma_1$,
so Lemma~\ref{lem:word} covers the four indicated words.
Appendix~\ref{app:limits} completes the proof of part 3 by treating all
step counts and the choice of $V$.

\section{Spectral cutoffs and the total angle}\label{sec:cut}

We turn to Theorem~\ref{thm:cut}. The positive argument works for
contractive spectral multipliers in sectors. Its key estimate adds
angles even when the intermediate operators do not commute. At equality
of the angle sum with $2\pi$, one can already keep a full turn inside
the permitted spectral ranges.

\subsection{A form convergence test}

Here and below $h=t/n$. In statements as $h\to0$ for multipliers that
also depend on $n$ we mean along every sequence $n\to\infty$,
$0<t=t_n\le T$, for every finite $T$. Write $U_j$ for a contractive
Borel multiplier of $A_j$ with symbol $z_j(\lambda)$, allowing dependence
on $n,t$, and put
\begin{equation}\label{eq:res-setup}
 W=U_r\cdots U_1,\qquad S_h=(I-W)/h,\qquad R_h=(I+S_h)^{-1}.
\end{equation}
Then $\norm{R_h}\le1$ by the geometric series. Given $f\in\HH$, set
$x_0=R_h f$, $x_j=U_jx_{j-1}$. Thus
\begin{equation}\label{eq:close}
 x_0-x_r=h(f-x_0),\qquad \norm{x_j}\le\norm f .
\end{equation}

\begin{lemma}\label{lem:form}
Suppose the symbols tend pointwise to 1. For each factor suppose
there is a nonnegative bounded Borel weight $w_j(\lambda)$ for each
step such that
\begin{align}
 \frac{w_j(\lambda)}h&\longrightarrow\lambda
      &&\text{uniformly on bounded spectral intervals},\notag\\
 \frac{1-\overline{z_j(\lambda)}}{\sqrt{h w_j(\lambda)}}&
 \longrightarrow-\ii\sqrt\lambda,\qquad
 \abs{1-z_j(\lambda)}^2\le K h\lambda w_j(\lambda)
      &&\text{pointwise, with uniform }K. \label{eq:weight}
\end{align}
Take the quotient to be zero at zeros of $w_j$. If for each $f$
\begin{equation}\label{eq:energy}
 \sum_{j=1}^r\ip{x_{j-1}}{w_j(A_j)x_{j-1}}=O_f(h),
\end{equation}
then $W^n f\to e^{-\ii t C}f$ uniformly on $[0,T]$ for $f\in\HH_0$,
with the identity convention at zero.
\end{lemma}
\begin{proof}
Pass to a weakly convergent subsequence of $x_0$. All intermediate
vectors have the same weak limit $x$, since $U_j^*\to I$ strongly.
The vectors $(w_j(A_j)/h)^{1/2}x_{j-1}$ are bounded by
\eqref{eq:energy}. Testing against vectors in bounded spectral intervals
of $A_j$ identifies their weak limit there as $A_j^{1/2}x$.
Exhausting the spectrum gives $x\in\DD(A_j^{1/2})$ and weak convergence
on the full space. The quotient in \eqref{eq:weight} applied to any
$y\in Q$ converges strongly to $-\ii A_j^{1/2}y$ by dominated convergence.
Pairing the two limits computes the limit of
$\ip y{(I-U_j)x_{j-1}}/h$. Summing and using \eqref{eq:close} gives
\[
 \ip y{f-x}=\ii\sum_j\ip{A_j^{1/2}y}{A_j^{1/2}x}\qquad(y\in Q).
\]
Consequently $x=(I+\ii C)^{-1}P_0 f$, with $P_0$ the orthogonal
projection onto $\HH_0$. By accretivity,
$\norm{x_0}^2\le\re\ip{x_0}f$, while $\re\ip x f=\norm x^2$.
This proves strong convergence of $R_h$ by uniqueness of the weak
limit.

To pass to powers take $f\in\DD(C^2)$, $w(s)=e^{-\ii sC}f$ and
$w_h(s)=R_h(I+\ii C)w(s)$. On $[0,T+1]$, $w_h\to w$ and $w_h'\to w'$
uniformly by strong convergence on compact sets. Also
$S_hw_h=(I+\ii C)w-w_h\to\ii Cw=-w'$ uniformly. It follows that
\[
 \sup_{0\le s\le T}\norm{Ww_h(s)-w_h(s+h)}=o(h).
\]
Throughout the $n$ steps we keep the same $R_h$ and $W$. Telescoping
costs $no(h)=o(1)$ along every sequence in question. Approximation
of the endpoints and density of $\DD(C^2)$ in $\HH_0$ finish the proof.
\end{proof}

\subsection{Adding the angles}

For $0<a<2\pi$ put
\[
 \mathcal L_a(x,y)=\tfrac12\cot(a/2)\norm{x-y}^2+\im\ip xy .
\]
If $a,b>0$ and $a+b<2\pi$, then
\begin{equation}\label{eq:add}
 \mathcal L_a(x,y)+\mathcal L_b(y,z)\ge\mathcal L_{a+b}(x,z).
\end{equation}
Indeed let $p=x-y$, $q=x-z$, $c=\cot(a/2)$ and $d=\cot(b/2)$.
Subtracting $\im\ip xz$ from the left gives
\[
 \tfrac12 c\norm p^2+\tfrac12d\norm{q-p}^2+\im\ip pq .
\]
Since $c+d=\sin((a+b)/2)/(\sin(a/2)\sin(b/2))>0$, its minimum over $p$
equals $(cd-1)\norm q^2/(2(c+d))$, attained at
$p=(d+\ii)q/(c+d)$. This proves \eqref{eq:add} by the
cotangent addition law.

Suppose $\sum_j\delta_j<2\pi$. Choose $\alpha_j>\delta_j$ with
$\alpha=\sum_j\alpha_j<2\pi$. For $0\le\theta\le\delta_j$,
\[
 \mathcal L_{\alpha_j}(1,e^{-\ii\theta})
 =\frac{2\sin(\theta/2)\sin((\theta-\alpha_j)/2)}{\sin(\alpha_j/2)}
 \le -c_j\theta
\]
with $c_j>0$, by strict separation and the derivative at zero.
For $z=s e^{-\ii\theta}$, $0\le s\le1$, this implies
\begin{equation}\label{eq:sector}
 \mathcal L_{\alpha_j}(1,z)\le -c|1-z|+K(1-|z|^2)
\end{equation}
for fixed $c>0$ and finite $K$, since the radial change on the left
and in $|1-z|$ is $O(1-s)$. All choices \eqref{eq:rules} are covered
for sufficiently small $h$. Applying the spectral theorem, adding
\eqref{eq:sector} along the intermediate vectors and using
\eqref{eq:add}, we obtain
\[
 c\sum_j\ip{x_{j-1}}{|I-U_j|x_{j-1}}
 \le K(\norm{x_0}^2-\norm{x_r}^2)-\mathcal L_\alpha(x_0,x_r)=O_f(h).
\]
The last bound uses \eqref{eq:close}. Thus $w_j=|1-z_j|$ works in
\eqref{eq:energy}. On bounded spectral sets the unmodified exponentials
eventually apply, while above the cutoff
$|1-z_j|\le2\le 2h\lambda/\delta_j$. Lemma~\ref{lem:form} gives the
positive assertion of Theorem~\ref{thm:cut}.

\subsection{A full turn inside the cutoffs}

Suppose $\sum_j\delta_j\ge2\pi$. Choose positive $\theta_j\le\delta_j$
with $\sum_j\theta_j=2\pi$, and put $b=\theta_1$, $a=2\pi-b$.
Use the reflection notation \eqref{eq:refl} with
\[
 \lambda_0=1,\quad\lambda_1=16,\quad
 \lambda_{j+1}=\lambda_j^8\ (j\ge1),\qquad p_j=\sqrt j/\lambda_j
 \ (j\ge1).
\]
The sums defining $u_0$ and $m$ are finite, and
$\sum_{j\ge1}p_j^2<1$. Set
\[
 A_1=bRDR,\qquad A_j=\theta_jD\quad(2\le j\le r).
\]
All operators are strictly positive with compact resolvent and the
same form domain $\DD(D^{1/2})$.

Fix $t>0$ and take
\begin{equation}\label{eq:ceil}
 n=\lceil t\lambda_k\rceil,\qquad h=t/n,\qquad
 \eta=2\pi(t\lambda_k-n)\in(-2\pi,0].
\end{equation}
The ceiling ensures that every site through $k$ is retained in each
spectral representation, even at equality. With $v,e,w,p$ as in
Lemma~\ref{lem:pair}, replace $R$ in the first multiplier by $R_w$.
The error over $n$ steps is $O(n\sqrt{k+1}/\lambda_{k+1})=o(1)$,
independently of the discarded multipliers. Replace the input $u$
by $v$ at cost $o(1)$. On the invariant first $k+1$ sites the step is
exactly
\[
 V_k=e^{-\ii ahD}R_w e^{-\ii bhD}R_w.
\]
Write $D_<$ for $D$ below $k$, $R_v=I-2vv^*$ there and
$H_k=aD_<+bR_vD_<R_v$ in this section only. Up to conjugation by a
phase on $e$, in operator norm,
\begin{equation}\label{eq:cutmatrix}
 V_k^n=e^{-\ii M_k}+o(1),\qquad
 M_k=\begin{pmatrix}tH_k&g_k v\\g_k v^*&\eta\end{pmatrix},\qquad
 g_k=4np\sin(b/2).
\end{equation}
To check the expansion, at $h\lambda_k=1$ the high phases multiply
to 1. In the second exponential the reflected high projection is
onto $R_we=e-2pv+O(p^2)$. The first-order upper block of the step
is $2p(1-e^{-\ii b})v$ and the diagonal corrections are
$-\ii tH_k/n$ and $-\ii\eta/n$. The norm remainder for the step
and for the corresponding single-step exponential is
$O_t((\lambda_{k-1}/n+p)^2)$. Multiplication by $n$ gives $o(1)$.

We next separate two large eigenvalues from the other modes. The
bounds
\begin{equation}\label{eq:Hcuts}
 aD_<\le H_k\le K D_<,\qquad \ip v{H_kv}\le K
\end{equation}
are uniform, since $\norm{D_<^{1/2}v}$ is bounded and $D_<\ge I$.
In particular $R_v$ is uniformly bounded in the form norm. By min--max
the eigenvalues of $H_k$ in increasing order lie in
$[a\lambda_j,K\lambda_j]$. The coupling is
$g_k=4t\sin(b/2)\sqrt k+o(1)$. For each large $l$, write $L=\lambda_l$
and choose $k>l+1$ so that
\[
 L^3\le g_k\le 2L^3,\qquad
 \dist(g_k,\pi/2+\pi\ZZ)=o(1)\quad(l\to\infty).
\]
Indeed choose a target $s_l$ in $\pi/2+\pi\ZZ$ within $\pi$ of
$3L^3/2$ and round $(s_l/(4t\sin(b/2)))^2$ to the nearest integer.

Let $v'$ be the normalized projection of $v$ onto the first $l+1$
eigenvectors of $H_k$. The next eigenvalue is at least $aL^8$, so
\eqref{eq:Hcuts} gives $\norm{v-v'}=O(L^{-4})$. Replacing $v$ in
the coupling by $v'$ costs $O(L^{-1})$ in the exponential by the
unitary integral estimate. The remaining high eigenvectors then
decouple. On the retained subspace plus the last site the matrix is
\[
 g_k(v'e^*+e(v')^*)+E,\qquad
 E=tH_k|_{\mathrm{retained}}\oplus\eta,\qquad \norm E=O_t(L).
\]
The simple eigenvalues near $\pm g_k$ are
\[
 \pm g_k+\tfrac12(t\ip{v'}{H_kv'}+\eta)+O_t(L^2/g_k),
\]
with normalized eigenvectors $(v'\pm e)/\sqrt2+O_t(L/g_k)$ after
choice of phases. Indeed the eigenvalue perturbations are bounded by
$\norm E$. Projecting the eigenvector equation off each of the two
unperturbed eigenlines and using the gap $g_k$ bounds the orthogonal
component by $O_t(L/g_k)$. Projecting back onto the line gives the
displayed shift. The shifts agree to first order, and $v'$ lies in
the two unperturbed lines' span. The transfer modulus is therefore
$|\sin g_k|+o(1)\to1$. This gives
\[
 \abs{\ip{e_k}{(U_r(h)\cdots U_1(h))^n u}}\longrightarrow1.
\]
Contractivity puts the output within $o(1)$ of a unit multiple of $e_k$,
so it tends weakly to zero.

For the second subsequence take $n=\lambda_k^3$ and use the normalized
projection $v_k$ of $u$ through site $k$ in the reflection. The same
telescoping error tends to zero. On the retained sites the exact
exponentials now all have small phase. A first-order expansion gives
a powered error $O_t(\lambda_k^2/n)$ compared with the evolution of
$aD+bR_{v_k}DR_{v_k}$, which preserves these sites.
Since $v_k\to u$ in the form norm, $R_{v_k}\to R$ in operator norm on
the form space. The forms converge there in norm to the form of $C$
and dominate $aD$. Subtracting the variational equations at $-1$ and
testing with the difference of the solutions bounds its form norm by
the form error times $O(\norm f)$ on input $f$. This gives resolvent
and hence strong group convergence. Density proves convergence of
the products on this subsequence, completing Theorem~\ref{thm:cut}.

\section{Common multipliers and moving cutoffs}\label{sec:mult}

\subsection{An energy estimate at the edge of the half-disk}

Use the notation of Lemma~\ref{lem:form} with $r=2$. For a contraction
symbol $z$ with $\im z\le0$, take $w(z)=|1-z^2|/2$. Since
\[
 |1-z^2|^2=(1-|z|^2)^2+4(\im z)^2,
\]
the spectral theorem gives
\begin{align*}
 \sum_{j=1}^2\ip{x_{j-1}}{w(U_j)x_{j-1}}
 &\le \tfrac12(\norm{x_0}^2-\norm{x_2}^2)
             -\im\ip{x_1}{x_2-x_0}=O_f(h).
\end{align*}
The imaginary parts combine into an endpoint difference because there
are two factors. For $z=\phi(h\lambda)$ the weight divided by $h$
tends to $\lambda$ uniformly on bounded spectral intervals. In the
quotient of \eqref{eq:weight} the needed bound is exactly
\[
 \frac{|1-z|^2}{h w(z)}=\frac{2|1-z|}{h|1+z|}\le 2K\lambda
\]
away from $z=1$. Condition \eqref{eq:cay} rules out $-1$.
Lemma~\ref{lem:form} proves sufficiency in Theorem~\ref{thm:mult}.

For the positive ranges of Theorem~\ref{thm:moving}, the symbols have
the same bounds uniformly for $0<t\le T$ and large $n$. On each bounded
spectral interval the exponential eventually applies since
$n\delta_n\to\infty$. All retained, clipped or reset phases belong to
$[0,\pi-\epsilon]$ for some $\epsilon>0$ and are at most $h\lambda$,
since $n\delta_n/T$ eventually exceeds each fixed replacement.
Use $\tan(\theta/2)\le K_\epsilon\theta$ there. For deletion use
$h\lambda>\delta_n\ge\epsilon$ at a zero symbol. This proves both
sufficient conditions.

\subsection{The effect of an almost resonant site}

We return to Lemma~\ref{lem:pair}, taking $\lambda_0=0$. The true
evolution on $u$ at time 1 is $e^{-2\ii m}u$. Write $z_k$ for the
common symbol on site $k$.

\begin{lemma}\label{lem:near}
Under the assumptions of Lemma~\ref{lem:pair} suppose
\[
 d=1+z_k\to0,\qquad n|d|\to\infty,\qquad d/|d|\to\xi,
 \qquad p_k^2=\frac{r_k |d|}{8n},
\]
where $r_k$ is positive and bounded. Then
\begin{equation}\label{eq:near}
 (XRYR)^n u=e^{-2\ii m}\exp(-r_k/\xi)u+o(1).
\end{equation}
\end{lemma}
\begin{proof}
In \eqref{eq:pair}, $1-q=d+O(1/n)\sim d$ and $p/|d|\to0$.
The eigenvalue of $T$ satisfying $\mu-1=o(|d|)$ is
\[
 \mu=1-\frac{2p^2(1+q)}{1-q}+O(p^4/|d|^3).
\]
Indeed the characteristic polynomial is $\mu^2-c(1+q)\mu+q$.
Putting $\mu=1+(1-q)y$ and dividing by $(1-q)^2$ gives
\[
 y^2+\left(1+\frac{2p^2(1+q)}{1-q}\right)y+
 \frac{2p^2(1+q)}{(1-q)^2}=0.
\]
Expand the root near zero, using $p^2/|1-q|^2\to0$.
By the second row its eigenvector with first coordinate one differs
from $(1,0)$ by $O(p/|d|)$. Since $T$ is a contraction, replacing
$(1,0)$ by this eigenvector costs $o(1)$ in the power. Now
$np^4/|d|^3=o(1)$ and $\mu-1=O(1/n)$, so
$2n\log\mu=-r_k/\xi+o(1)$. Apply \eqref{eq:pair}.
\end{proof}

\subsection{Necessity in the two criteria}

In the following examples choose the indices recursively, making
$\lambda_k>2\lambda_{k-1}$, $\lambda_1>1$, $L^2/n_k<1/k$ and
$p_k\le 2^{-k}/n_{k-1}$ with $n_0=1$. These conditions give the tail
estimate in \eqref{eq:scales}. At the finite set of earlier sites, the
derivative of a fixed admissible function gives symbol errors below
$1/(kn_k)$ for all sufficiently large $n_k$. For the moving cutoffs
we use subsequences with $n_k\delta_{n_k}\to\infty$ when applying
Lemma~\ref{lem:pair}. In each case the stated choices allow arbitrarily
large indices once the earlier sites are fixed.

\paragraph{A fixed multiplier.}
If \eqref{eq:cay} fails and $\phi$ never equals $-1$, choose $s_k$
bounded away from zero with $d_k=1+\phi(s_k)$ satisfying
$s_k|d_k|\to0$. This follows from the derivative at zero and
$|1-\phi|\le2$. Pass to a subsequence with $d_k/|d_k|\to\xi$ and
$\sum s_k|d_k|<1/100$. Take $\lambda_k=n_k s_k$ and
$p_k^2=|d_k|/(8n_k)$ with $n_k|d_k|\to\infty$. Then $m<1/100$ and
\eqref{eq:near} produces the extra factor $e^{-1/\xi}\ne1$.

If $\phi(s_*)=-1$, take $\lambda_k=n_k s_*$ and $p_k=\pi/(4n_k)$,
making $m<1/100$ by increasing the indices. In \eqref{eq:pair}
$q=e^{\ii m_v/n}$, so replacing it by 1 costs at most $2m_v$ after
powering. The resulting rotation through $-4n\arcsin p_k\to-\pi$
sends $(1,0)$ to $(-1,0)$ in the limit. This excludes the required
limit and proves Theorem~\ref{thm:mult}.

\paragraph{A moving upper endpoint.}
If $\limsup\delta_n\ge\pi$, choose a subsequence with
\[
 \epsilon_k=\max\{(\pi-\delta_{n_k})_+,n_k^{-1/2}\}\to0,\qquad
 \lambda_k=n_k(\pi-\epsilon_k).
\]
The high site is retained, $d_k=1-e^{\ii\epsilon_k}$ and $\xi=-\ii$.
Choose $r_k\in(0,2\pi]$ with cluster set $[0,2\pi]$ and put
$p_k^2=r_k|d_k|/(8n_k)$. We can keep $\sum\lambda_k p_k^2<1/100$
by taking the indices sparse, since each term is $O(\epsilon_k)$.
Equation~\eqref{eq:near} gives the entire circle of phases.

\paragraph{A moving lower endpoint.}
If $n\delta_n$ stays bounded along a subsequence, pass to a finite
limit there. Take $B=0$ and $A=\lambda I$ in dimension one with
$\lambda$ above the limit and its phase distinct from the limiting
clipped or reset phase. Deletion gives zero. Finally suppose
$n\delta_n\to\infty$ but $\liminf\delta_n=0$ and both rules are deletion.
Take $\lambda_k=2n_k\delta_{n_k}$ and $p_k^2=1/(4n_k)$ along a
subsequence with $\sum\delta_{n_k}<1/100$. Here $q=0$ in
\eqref{eq:pair}, so the scalar factor $c^{2n}$ tends to $e^{-1}$.
This proves Theorem~\ref{thm:moving}.

\appendix
\section{All subsequential limits of the Jacobi example}\label{app:limits}

Return to the notation of Sections~\ref{sec:jacobi}--\ref{sec:scalar}.
Fix $t>0$ and a word \eqref{eq:word}. Put
\[
 \mathcal U_t=\{e^{-2\ii tT_s}:s\in\ext\},\qquad
 Q_t(\rho,a)=J^*e^{-2\ii tK_{\rho,a}}J.
\]
Define $E_t\subset(0,\infty)\times\RR$ by the following scalar test.
A pair $(\rho,a)$ belongs to $E_t$ if there are $k\to\infty$ and positive
integers $m=m_k$ with $\gamma_m\ne0$ such that
\begin{equation}\label{eq:Et}
 \rho_{k,m}\to\rho,\qquad
 \dist\left(d_k-\Gamma_k/\rho_{k,m}^2-a,\ (\pi m/t)\ZZ\right)\to0 .
\end{equation}
The condition involves only the coefficients of the word and the
entries of the construction.

\begin{theorem}\label{thm:all}
For every choice of the initial diagonal $V$ the weak operator cluster
set is
\begin{equation}\label{eq:wot}
 \mathcal U_t\ \cup\ \{Q_t(\rho,a):(\rho,a)\in E_t\}.
\end{equation}
For each fixed word, $E_t=(0,\infty)\times\RR$ for almost every $t>0$.
For almost every $(v_0,\ldots,v_4)\in[0,1]^5$, simultaneously for all
words and all $t\ne0$, the strong operator cluster set is $\mathcal U_t$.
\end{theorem}

\subsection{Away from resonance}

For every sufficiently large $n$ choose $k$ with
$D_-^6\le n<d_k^6$ and $D_-=d_{k-1}$. Let $m$ be a nearest integer to
$td_k/(\pi n)$ and $\delta=d_k-\pi mn/t$. If $|\delta|\le D_-^{5/2}$
then $m\ge1$ and Lemma~\ref{lem:res} applies.

Suppose $|\delta|>D_-^{5/2}$. The cut after site $k$ still costs
$o(1)$ by \eqref{eq:tail}. Put $\theta=td_k/n$, $Z=I_k\oplus e^{-2\ii\theta}$.
The gap $g=|1-e^{-2\ii\theta}|$ satisfies $g\ge c_t|\delta|/n$
by nearest-integer choice. Expand the cut word for one step about the
exact diagonal phases $a_j\theta$. It has the form
\[
 Z+E+O(\epsilon^2),\quad \epsilon=D_-/n,\qquad
 \norm E=O(\epsilon),\quad E_{\rm diag}=(-2\ii tH_k/n)\oplus0
\]
where the diagonal refers to the two blocks. Differentiating unitarity
gives $Z^*E+E^*Z=0$. Solve $[Z,X]=-E_{\rm off}$ by
$X_{12}=-E_{12}/(1-e^{-2\ii\theta})$, $X_{21}=-X_{12}^*$, with zero
diagonal blocks. Then $\norm X=O(\epsilon/g)=o(1)$.
Conjugating by $e^{-X}$ on the left and $e^X$ on the right leaves
\[
 Z+E_{\rm diag}+O(\epsilon^2/g).
\]
Indeed the second commutator of $Z$ has norm at most
$2\norm{[Z,X]}\norm X$. Replacing the low block by $e^{-2\ii tH_k/n}$
and taking powers costs $O(n\epsilon^2/g)=O_t(D_-^2/|\delta|)=o(1)$.
The two outer conjugations tend to identity. Thus the products converge
on fixed inputs to the Friedrichs evolution along every such sequence,
by the finite-section argument of Lemma~\ref{lem:limits}.

\subsection{The weak operator limits}

In the resonant case $\gamma_m=0$ also gives the Friedrichs limit.
For $\gamma_m\ne0$ take a subsequence on which $\rho_k=\rho_{k,m}$
has a limit in $[0,\infty]$. If $\rho_k\to0$, take a further limit of
$\rho_k^2\delta-\Gamma_k$ in $\ext$. Lemma~\ref{lem:limits} gives the
corresponding extension. If $\rho_k\to\infty$ it gives the Friedrichs
limit. For a positive finite limit $\rho$, extract a further limit of
$a_k=\delta-\Gamma_k/\rho_k^2$. If $|a_k|\to\infty$ we again get the
Friedrichs limit. A finite limit $a$ gives the weak limit $Q_t(\rho,a)$
by the moving-coordinate argument of Lemma~\ref{lem:lattice}, and
satisfies \eqref{eq:Et}.

Conversely, for a sequence in \eqref{eq:Et} use the integer $n$
corresponding to the nearest lattice point. Since
$|\gamma_m|=O(1/m)$ and $|c_{k-1}|\le1$, the boundedness of
$\rho_{k,m}$ implies $m=O(1/|p_k|)=O(3^k)$. Hence
$n\asymp_t d_k/m$ lies in the chosen window, and
$|\delta|=O(D_-)$ by \eqref{eq:gamma} and positive limiting $\rho$.
This realizes $Q_t(\rho,a)$. Proposition~\ref{prop:attain} gives the
other limits.

For the almost-everywhere assertion fix one $m$ with $\gamma_m\ne0$.
For each positive rational $r$ use the indices $k=6l+3$ with $r_l=r$.
Eventually $\rho_{k,m}=r/|\gamma_m|=\rho$. The frequencies
$\xi_k=(d_k-\Gamma_k/\rho^2)/(\pi m)$ are eventually increasing and
separated by at least one. Thus $t\xi_k$ is uniformly distributed
modulo one for almost every $t$. Indeed, for each nonzero integer $h$
the average of the first $N$ exponentials $e^{2\pi\ii h t\xi_k}$ has
squared integral on a bounded interval $I$ of order at most
$O_{h,I}((1+\log N)/N)$ by integration of the cross terms. Apply
summability along $N=j^2$, fill the gaps by boundedness, and use
Weyl's criterion. Intersecting over the countably many $r$ gives
\eqref{eq:Et} for every real $a$ and a dense set of $\rho$.
Diagonal selection gives every pair. In particular, for each fixed
word even if $\gamma_1=0$, at almost every time all the scalar and
noncompactness conclusions of Theorem~\ref{thm:main}(2) hold.
Indeed the full set of parameters gives \eqref{eq:vanish} directly
under either contrary hypothesis, using also \eqref{eq:aux}.

\subsection{Excluding additional strong limits}

A weakly convergent sequence of unitaries converges strongly precisely
when its limit is an isometry, by the norm identity on each input.
If $Q_t(\rho,a)$ is isometric then $e^{-2\ii t K_{\rho,a}}$ maps
$J\HH$ into itself, hence onto itself by codimension one.
Thus $e_*$ is an eigenvector of this unitary. By \eqref{eq:K}
an eigenvector of $K_{\rho,a}$ orthogonal to $e_*$ would give an
eigenvector of $F$ with $\beta(f)=0$, which the last paragraph of
Lemma~\ref{lem:sep} excludes. Since $K_{\rho,a}$ has compact resolvent,
all its eigenvalues are simple and $e_*$ has nonzero component at each.
Consequently its spectrum lies in a single translate of
$(\pi/t)\ZZ$ if the compression is isometric.

We exclude all such lattice spectra by varying the five initial
entries. Indicate the dependence on $v=(v_0,\ldots,v_4)$ by
superscripts. Since $S^v=S^0+V$ and $F^v=F^0+V$, write
\[
 p^v=g+\kappa p^0,\qquad g\in\DD(F^0),\qquad F^0g=-Vp^v .
\]
The real $\kappa$ is nonzero by invertibility of $F^v$. It is positive
by continuity from $v=0$, using \eqref{eq:ratio} for uniform summability.
The boundary functional transforms according to
\[
 \beta^v(f)=\ip{g}{F^0f}+\kappa\beta^0(f)+\ip{p^v}{Vf}
             =\kappa\beta^0(f),
\]
since $F^0g=-Vp^v$. Changing coordinates by
$f+\alpha p^v=(f+\alpha g)+\kappa\alpha p^0$ in \eqref{eq:K} gives
\begin{equation}\label{eq:reparam}
 K^v_{\rho,a}
   = K^0_{\rho/\kappa,\ a+\kappa\beta^0(g)/\rho^2}+(V\oplus0).
\end{equation}
We can therefore work with $K^0_{r,b}+(V\oplus0)$ for free parameters
$r>0$, $b\in\RR$.

Local simple eigenvalue branches and their spectral projections depend
real analytically on $(v,r,b)$. Indeed \eqref{eq:Kres} at $z=\ii$
and the bounded perturbation resolvent identity give an analytic compact
resolvent. Integrating the resolvent of this compact operator around
an isolated nonzero eigenvalue gives the local projection.
For a normalized eigenvector $(u,w)$ at $\lambda$, $u$ is a nonzero
multiple of $p^v(\lambda)$ by \eqref{eq:reparam}, the domain condition
and the recurrence. At fixed $r,b$ the operator domain is fixed and
differentiating the eigenvalue equation gives
$\partial_{v_j}\lambda=|u_j|^2$.
For fixed $v$ the polynomials $p^v_j(\lambda)^2$, $0\le j\le4$, have
distinct degrees $0,2,4,6,8$. Their evaluation vectors span $\RR^5$
on the infinite spectrum, since a nonzero polynomial has finitely many
zeros. Hence five eigenvalues can be chosen with nonsingular Jacobian
in $v$.

Locally these five eigenvalues together with $r,b$ are smooth
coordinates. A lattice spectrum puts the five eigenvalues in
\[
 \bigcup_{q\in\ZZ^5}\{c\mathbf1+hq:c,h\in\RR\}.
\]
Including $r,b$ gives a countable union of sets of dimension at most
four. Under the inverse coordinate maps and projection to $v$ these
have five-dimensional measure zero by local Lipschitz continuity.
A countable cover of the interior parameter space suffices, and the
boundary of the cube is null. The excluded set is independent of the
word and time. This finishes Theorems~\ref{thm:all} and \ref{thm:main}.

\subsection{Sparsity in the step count}

\begin{corollary}\label{cor:sparse}
For every fixed word and $t\ne0$ there is a set $N_t$ of integers,
independent of the input, such that
\[
 \sum_{n\in N_t}n^{-\alpha}<\infty\quad(\alpha>0),\qquad
 W_n(t)\xrightarrow[n\to\infty,\ n\notin N_t]{\sot} e^{-\ii tC}.
\]
In particular the Ces\`aro means of the squared error on each vector
tend to zero at every time.
\end{corollary}
\begin{proof}
For $t>0$ include only resonant indices $|\delta|\le D_-^{5/2}$
with $\gamma_m\ne0$, $\rho_{k,m}\le k$ and
$|\rho_{k,m}^2\delta-\Gamma_k|\le k$. Outside this set the preceding
subsequence analysis gives a further Friedrichs subsequence from
every subsequence. Inside it $m=O(k3^k)$ since $|\gamma_m|=O(1/m)$.
For each $m$ the last inequality allows at most
$1+O_t(k9^k/m)$ integers $n$ since $\rho_{k,m}\ge c3^{-k}$.
The count at level $k$ is at most exponential in $k$ and every such
$n$ is at least $d_{k-1}^6$. This proves summability. The last assertion
follows from boundedness and zero natural density. Conjugation gives
the result for $t<0$.
\end{proof}

\section{Small positive form perturbations}\label{app:small}

The question of splitting a time-dependent form sum was posed by
Vuillermot and Wreszinski \cite[Remark (3), p.~325]{VW}.
Colbrook \cite{Colbrook} gives counterexamples to the exponential and
resolvent products with time-dependent perturbations, including an
exponential example with uniformly bounded perturbations. For a
constant positive perturbation the resolvent product converges by
\cite{Lapidus}. We show that the exponential product can still fail on
every nondegenerate interval, even with an arbitrarily small relative
form bound.

\begin{proposition}\label{prop:small}
Given $0<\eta<1$, Theorem~\ref{thm:main}(2) and the realization of
every extension in part 3 hold in each of the following settings.
\begin{enumerate}
\item $\DD(A)=\DD(B)$ and $0<B\le\eta A$ in form order.
\item $\DD(A)\subsetneq\DD(B)$ and
$\norm{B^{1/2}A^{-1/2}}_{\rm HS}^2<\eta$.
In this case $B$ has relative form bound zero.
\end{enumerate}
Both summands are strictly positive with compact resolvent. In both
cases the algebraic sum is closed with deficiency indices $(1,1)$.
\end{proposition}

\begin{proof}
Take $V=0$, $0<q<\eta/10$ and set $q_j=q$ in case 1 and $q_j=q2^{-j}$
in case 2. Keep $d_{j+1}=d_j^8$ with $d_0\ge16$ sufficiently large.
Keep the average $H$, its solution $p$, and $c_{k-1}$ for $3\mid k$
from \eqref{eq:choices}. Use diagonals $(2-q_j)d_j$ and $q_jd_j$
for $A$ and $B$. At edge $j$ use
\[
 \begin{aligned}
 A_{j,j+1}&=(2-q_{j+1}-z_j)b_j,\\
 B_{j,j+1}&=(q_{j+1}+z_j)b_j,
 \end{aligned}
 \qquad
 z_j=\begin{cases}
 -q_{j+1}&j\equiv0\pmod3,\\
 2-q_{j+1}&j\equiv1\pmod3,\\
 c_j&j\equiv2\pmod3.
 \end{cases}
\]
Each edge has size at most $4d_j$. After scaling by the inverse square
root of each operator's own diagonal the off-diagonal entries are
bounded by $4d_j^{-7/2}/\sqrt{q_j q_{j+1}}$. Choose $d_0$ so this is
at most $1/8$ for all $j$. The block forms then lie between $3/4$ and
$5/4$ times their diagonals. Thus $A\ge D$, $B\le(5/4)qD$, and both
have compact resolvent. As in Lemma~\ref{lem:domains}, $\DD(A)=\DD(D)$.
The bounded entries of $BD^{-1}$ on blocks of size at most three give
$\DD(D)\subseteq\DD(B)$. For constant $q$ the determinants of these
blocks are at least $(3q/4)^3$, giving equality.

For decreasing $q_j$ the vector $\sum_{l\ge1}d_{3l}^{-1}e_{3l}$ lies
in $\DD(B)\setminus\DD(D)$, since edge $3l$ of $B$ vanishes and
$\norm{Be_{3l}}/d_{3l}\le q_{3l}+4d_{3l-1}/d_{3l}$. Furthermore
\[
 \norm{B^{1/2}A^{-1/2}}_{\rm HS}^2
 \le\norm{B^{1/2}D^{-1/2}}_{\rm HS}^2\norm{D^{1/2}A^{-1/2}}^2
 \le\sum_jq_j=2q .
\]
Splitting $\sum q_j d_j|x_j|^2$ into a finite head and a small tail
gives infinitesimal form boundedness. In both cases the algebraic
half-sum is $S$ on $\DD(D)$ and the half form sum is $F$ by the common
form core.

For the resonance calculation use only $k$ divisible by 3. At site
$k$ the diagonal in factor $j$ is $w_jd_k$, with $w_j=2-q_k$ for
$X_j=A$ and $w_j=q_k$ for $X_j=B$. Put $u_j=\sum_{i<j}a_i w_i$.
The total signed length is still 2. The edge coefficient in units
of $b_{k-1}$ is $w_j+\sigma_j c_{k-1}$. In the first-order integral
the $w_j$ terms integrate over the whole path and cancel, so replace
$\gamma_m$ by
\[
 \gamma_m(q_k)=\tfrac12\sum_j\sigma_j
       \int_0^{a_j}e^{\ii\pi m(u_j+w_js)}\,\dd s .
\]
The tail edge belongs to $A$ with high diagonal at least $d_{k+1}$,
so the cut estimate and the expansion of Lemma~\ref{lem:res} apply.

For constant $q$ the weighted passage function in Lemma~\ref{lem:word}
is $N_B/q-N_A/(2-q)$ with integer counts $N_A+N_B=1$ almost everywhere.
It has mean zero and cannot vanish, since vanishing would imply
$N_B=q/2$. For decreasing $q_k$, the limiting coefficients for $m\ge1$ are
\[
 \gamma_m(0)=\tfrac12\sum_{X_j=B}a_j
          \exp\left(2\pi\ii m\sum_{i<j,\ X_i=A}a_i\right).
\]
The $A$ segments alone traverse the whole path at the limit. Some
coefficient is nonzero by Fourier uniqueness, since a finite atomic
signed measure of mass one differs from normalized Lebesgue measure.
In either case choose a fixed $m$ for which $|\gamma_m(q_k)|$ stays
bounded below. Then $k=6l$ realizes every extension by
\eqref{eq:select}.

For $AB$ the coefficient
\[
 \gamma_1(q)=\tfrac12(1/q+1/(2-q))
                  \int_{2-q}^2e^{\ii\pi v}\,\dd v
\]
has nonzero modulus tending to $1/2$ at zero. Cyclic shifts, including
splitting an end stage, preserve this modulus. For $k=6l+3$ the
parameters $|p_k|/(c_{k-1}|\gamma_1(q_k)|)$ thus have every positive
cluster value. Lemma~\ref{lem:lattice} and the proof of
Lemma~\ref{lem:sep} apply with the same $F$ and $p$.
\end{proof}

\end{document}